\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,booktabs,microtype,hyperref}
\hypersetup{hidelinks,pdfauthor={Sultan Zhanakhmetov}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}[section]
\newsavebox{\statementbox}
\newenvironment{resultbox}{\par\nopagebreak\addvspace{6pt}\noindent
\setlength{\fboxsep}{6pt}\setlength{\fboxrule}{.4pt}%
\begin{lrbox}{\statementbox}\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}\begin{lemma}}%
{\end{lemma}\end{minipage}\end{lrbox}\fbox{\usebox{\statementbox}}\par\smallskip}
\DeclareMathOperator{\sech}{sech}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\EE}{\mathbb E}
\newcommand{\K}{\mathsf K}
\newcommand{\Vd}{\mathcal V}
\newcommand{\eps}{\varepsilon}

\newcommand{\fp}{\operatorname{fp}}
\newcommand{\Tr}{\operatorname{Tr}}
\allowdisplaybreaks
\title{The full spectrum of Cauchy matrices\\on analytic midpoint grids}
\author{Sultan Zhanakhmetov\\ \small\href{https://orcid.org/0009-0001-4191-7689}{ORCID 0009-0001-4191-7689}}
\date{31 December 2026}
\begin{document}\maketitle
\begin{abstract}
For a fixed analytic grid with positive speed and strictly concave full potential, we give a relative approximation to every eigenvalue of the midpoint discretization of the Cauchy kernel. The constrained Green energy gives a common action. At the upper end, a gamma phase enters when the interval touches zero, while a compact integral operator supplies the first levels on a separated interval. At the lower end a factorial correction works in both geometries. We prove the matching estimates for indices tending to either end at arbitrary rates. For the continuous separated operator we also derive a term $-1/(4(k-1/2))$ in the logarithm of its $k$-th eigenvalue.
\end{abstract}

\section{One question, two upper ends}
How accurately can a quadrature rule predict an eigenvalue much smaller than the error of the quadrature itself? Consider
\[
 t_i=(i+1/2)/n,\quad x_i=z(t_i),\quad d_i=z'(t_i)/n,\qquad
 K_n=\left(\frac{\sqrt{d_i d_j}}{x_i+x_j}\right)_{0\le i,j<n}.
\]
Write $\lambda_1\ge\cdots\ge\lambda_n>0$. We measure the relative error of each eigenvalue, uniformly in its index.

For $z(t)=t$ this is the Hilbert matrix. The upper levels have a logarithmic scale, the central ones are exponentially small and the last few have successive ratios of order $n$. Moving the interval even a fixed distance away from zero changes the first of these descriptions. Each upper level then converges to a positive eigenvalue of a compact operator. The lower levels still have factorial ratios. Figure~\ref{fig:both} illustrates the difference.

\paragraph{Assumptions.} Throughout, $z$ is real analytic on a neighborhood of $[0,1]$, $z(0)\ge0$ and $z'>0$ on the closed interval. On $X=[z(0),z(1)]$ set
\[
 g=(z^{-1})',\quad G(x,y)=\log\frac{x+y}{|x-y|},\quad
 V(x)=2\int_X G(x,y)g(y)\dd y .
\]
We require $V''(x)<0$ in the interior of $X$, in the physical variable $x$.
Write $G\rho$ for the potential and $I(\rho)=\int G\rho\dd\rho$. Define
\begin{equation}\label{action}
 F(q)=\min_{0\le\rho\le g\,dx,\ \rho(X)=q} I(\rho),\quad
 S_z(q)=F'(q),\quad Q_z=S_z^{-1}.
\end{equation}
The argument of $Q_z$ is the action. In the notation of \cite{central} for the Hilbert matrix this means $Q_z(S(M))=Q(M)$.

\begin{figure}[ht]
\centering\includegraphics[width=\linewidth]{spectra.pdf}
\caption{All 60 eigenvalues on each grid. The curves use the two rules below. The lower panels resolve errors invisible on the logarithmic scale of the upper panels.}\label{fig:both}
\end{figure}

\paragraph{The common part.} Put
\[
 \ell=k-\tfrac12,\quad j=n-k,\quad E=n S_z(\ell/n),\qquad
 R_j=\sqrt{2\pi}\frac{(j+1/2)^{j+1/2}e^{-(j+1/2)}}{j!}.
\]
In the middle the answer is $2\pi e^{-E}$. At the bottom we keep $R_j$ even for $j=0$, where it equals $\sqrt{\pi/e}$. It tends to one as $j\to\infty$. Two different upper corrections complete the formula.

\paragraph{Touching zero.} For $z(0)=0$ set $C_z=8z(1)/z'(0)$ and
\[
 \gamma(a)=\Im\{2\log\Gamma(1+ia)-3\log\Gamma(1/2+ia)\},\qquad
 \Delta(a)=\gamma(a)-\pi/2+a\log a-a .
\]
Continue the logarithms from the positive real axis. This is the difference $\theta_\alpha-\theta_\alpha^\infty$ at $\alpha=1$ in \cite{upper,hilb}. Use
\begin{equation}\label{phase}
 \pi nQ_z(\pi a/n)+\Delta(a)=\pi\ell,\quad
 0<a\le n S_z(1-1/(4n))/\pi .
\end{equation}
Our approximation is
\begin{equation}\label{touch}
 \Lambda_{n,k}=\pi\sech(\pi a)R_j .
\end{equation}

\paragraph{Separation.} If $z(0)>0$, let $\mu_k$ be the decreasing eigenvalues, starting with $k=1$, of $Cf(x)=\int_X f(y)/(x+y)\dd y$ on $L^2(X,dx)$. For the elliptic integral $\K(m)=\int_0^{\pi/2}(1-m\sin^2 t)^{-1/2}\dd t$ put
\[
 m_0=(z(0)/z(1))^2,\qquad \tau=2\pi\K(m_0)/\K(1-m_0).
\]
Use the fixed continuous spectrum once for the whole sequence of grids:
\begin{equation}\label{sep}
 \Lambda_{n,k}=\mu_k\exp(\tau\ell-E)R_j .
\end{equation}

\begin{theorem}\label{main}
For each fixed $z$ as above, equation \eqref{phase} in the touching case has exactly one root in the indicated interval for all large $n$ and every $k$. In both cases
\[
 \max_{1\le k\le n}|\log(\lambda_k/\Lambda_{n,k})|\longrightarrow0 .
\]
For $k\le A\log n$ the error in \eqref{touch} is $O_{A,z}(1/n)$ in logarithms. For each fixed $k$ the error in \eqref{sep} is $O_{k,z}(1/n)$.
In either geometry, uniformly for $0\le j=o(n)$,
\begin{equation}\label{low}
 \log\lambda_{n-j}=\log(2\pi R_j)-n S_z(1-(j+1/2)/n)+O_z((j+1)/n).
\end{equation}
\end{theorem}

\begin{proposition}\label{cont}
For each fixed separated interval,
\begin{equation}\label{corr}
 \log\mu_k=\log(2\pi)-\tau\ell-\frac1{4\ell}+o(k^{-1}).
\end{equation}
\end{proposition}
The coefficient is independent of the ratio of the endpoints. Its proof in Appendix~\ref{app} also fixes the absolute index.

\subsection*{Context and scope}
The reflected finite Hilbert transform between $-X$ and $X$ has singular values $\mu_k/\pi$ with the usual $1/\pi$ normalization. Katsevich and Tovbis \cite{KT} studied the disjoint case. Bertola, Katsevich and Tovbis \cite[Section 7.1, (7.26)]{BKT} explicitly recover the four-endpoint exponential rate with an $O(1)$ term in the exponent. That comparison alone does not specify a relative constant.

There is a more precise precedent. The Laplace transform from $X$ to the positive half-line has Gram operator $C$. With $\gamma_0=z(1)/z(0)$ and $p=((\gamma_0-1)/(\gamma_0+1))^2$, substitution of (3.105) into (3.106) of Lederman \cite{Led}, squaring and setting his index to $k-1$, gives
\[
 \mu_k=2\pi\exp\{-\pi\ell\K(1-p)/\K(p)\}(1+O(1/k)).
\]
Landen's transformation gives $\pi\K(1-p)/\K(p)=\tau$. The proofs are deferred there. We claim no priority for the continuous leading term or the half shift. The explicit correction in \eqref{corr} is finer than this error bound. We make no priority claim for its coefficient.

For finite matrices, discrete rational approximation \cite{BG} and the counting estimates of \cite{central} give context for the exponential scale. The fixed-fraction theorem of \cite{middle} treats $k=nq+O(1)$ for each fixed $q$. The result for generalized Hilbert matrices \cite{hilb} uses commuting difference equations. Here both $q$ and the grid spacing matter, and we do not assume a commuting matrix. The smallest-level results for moment matrices \cite{WW,Kal} and the different spectral regimes in Slepian's concentration problem \cite{Slep} provide useful comparisons.

The Cauchy determinant leads to the $O(2)$ interaction, also encountered in spectral traces \cite{MZ,KMZ,Zak}. Our discrete argument uses saturation and discrete loop equations, subjects developed in \cite{BKMM,BGG}. The continuous normalization imported from \cite{middle} uses \cite{BGunit,BGK}. For the small cloud at the bottom we use a change of variables in the spirit of \cite{Sh,BFG}, keeping the diagonal Jacobian. The size of this cloud need not tend to infinity.

\section{Guide to the proof}
A product of many levels is accessible through a determinant. Recovering one level requires extra accuracy. For $Z_k=e_k(K_n)$ the error in the logarithm of $Z_k$ must cancel upon taking the adjacent difference. Even after it cancels, $Z_k/Z_{k-1}$ is generally not an eigenvalue. We count zeros of the rescaled characteristic polynomial to recover the index.

\begin{center}\small
\begin{tabular}{@{}p{.29\linewidth}p{.64\linewidth}@{}}
\toprule Range & Argument and quantity controlled\\\midrule
Touching, $k=O(\log n)$ & Trace norm comparison and the Hilbert phase of \cite{upper}.\\
Touching, $\log n\ll k\ll n$ & Two Hardy space bounds with complementary midpoint products.\\
Separated, fixed $k$ & Quadrature of rank-one operators.\\
Separated, $1\ll k\ll n$ & A discrete deformation from the uniform Vandermonde sum.\\
$k/n$ in a compact subset of $(0,1)$ & Transfer of a fixed continuous normalization along moving masses.\\
$n-k=o(n)$ & Complementary minors and an analytic transport of the semicircle.\\\bottomrule
\end{tabular}
\end{center}
The two upper transitions require different arguments. At contact the local logarithmic spacing tends to zero and moving the index by a bounded amount costs $o(1)$ in the exponent. Under separation that move costs a nonzero constant. The discrete deformation must therefore retain the half shift. At the opposite end the spacing diverges, so we keep the exact finite factorial.

\paragraph{Notation.}
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule Symbol & Meaning\\\midrule
$t_i,x_i,d_i$ & Midpoint, physical node and quadrature weight\\
$g,\rho_q,\eta_{\bar q}$ & Full density, occupied measure, hole measure of mass ${\bar q}$\\
$[u_q,v_q]$ & Interval on which neither constraint is active\\
$V_*,x_*,\kappa$ & Maximum of $V$, its location and $4x_*^2(-V''(x_*))$\\
$F,S_z,Q_z$ & Minimum energy, action and inverse action\\
$\ell,j,E$ & $k-1/2$, $n-k$ and $nS_z(\ell/n)$\\
$\Delta,C_z,R_j$ & Phase difference, contact scale and factorial correction\\
$\mu_k,\tau$ & Continuous level and limiting slope in the separated case\\
$\Lambda_{n,k}$ & Approximation in \eqref{touch} or \eqref{sep}\\
$h,\nabla_h,\mathcal M$ & Mesh $1/n$, centered difference and deformed transform in Section 5\\
$\bar q,\bar q_0,\mathcal F(\bar q)$ & Hole fraction $m/n$, its interior limit and $F(1)-F(1-\bar q)$\\
$T_+,T_0$ & Liouville lengths of the interval and half the gap in Appendix A\\
$e_m(A)$ & Sum of principal minors of order $m$, with $e_0=1$\\
$\mathcal V(y)$ & Vandermonde product $\prod_{i<j}(y_j-y_i)$\\\bottomrule
\end{tabular}
\end{center}
We use the regularity criterion and the fixed-field integral normalization of \cite{middle} as stated results, and the bounded-parameter quantization theorem of \cite{upper}. We give the moving-parameter arguments below. In particular the conclusion of the fixed-fraction theorem is never applied to a moving fraction.

\section{The action and the inverse count}\label{geom}
The interval on which particles and holes coexist controls the derivative of the action. We first identify that derivative, then resolve its logarithmic singularity at contact. An equivalent for the action alone would lose the constant inside the logarithm.

\subsection{One interval}
In the variable $\log x$ the kernel is
$2\sum_{h\ge0} e^{-(2h+1)|u|}/(2h+1)$ at difference $u$. Each summand has positive Fourier transform. This gives strict positivity for signed measures of finite absolute energy by truncation. Existence in \eqref{action} follows by weak compactness and lower semicontinuity (at the corner assign the kernel value zero). Thus the minimizer $\rho_q$ is unique. The full density has no atom at zero.

The bi-Lipschitz bounds on $z$ give the grid hypothesis of \cite[Theorem 1.3]{middle}, with exponent one at contact. By that criterion the hole measure $\eta_{1-q}=g\,dx-\rho_q$ is supported on $I_q=[u_q,v_q]\Subset X^\circ$ for $0<q<1$. Its density is a positive analytic factor times $\sqrt{(x-u_q)(v_q-x)}$, strictly below $g$ there. Analyticity of the factor follows also from finite Hilbert inversion in $x^2$ as used below. The endpoints are continuous in $q$ and $2G\rho_q$ equals a level on $I_q$ and is strictly below it outside. This level equals $F'(q)$: the variational inequality and positivity give the supporting line, and adding or subtracting a small smooth mass in the open band gives the reverse first-order bound.

The derivative of $V(z(t))/2$ contains $\log((1-t)/t)$ from the logarithmic singularity. The log divided difference has bounded derivative, and the derivative contributed by $\log(z(t)+z(s))$ is nonnegative and bounded near 1. Strict concavity therefore gives a unique nondegenerate interior maximum $V_*=V(x_*)$. The potentials converge uniformly at the two limiting masses by truncation of the logarithm against the bounded density. Thus $S_z(0)=0$ and $S_z(1)=V_*$.

For $q'>q$ put $\xi=\rho_{q'}-\rho_q$ and $\delta S=S_z(q')-S_z(q)$. Wherever mass is added the old constraint had slack, and wherever it is removed the new constraint has slack. Consequently $0<2I(\xi)\le(q'-q)\delta S$. Let $J$ and $H$ be the intersection and convex hull of the two bands for nearby masses. The potential $2G\xi$ is $\delta S$ on $J$ and $\xi$ is supported on $H$. Write $e(U)$ for the least energy of a probability on $U$ with kernel $2G$. Testing against both equilibrium probabilities and using Cauchy--Schwarz gives
\[
 e(H)\le\delta S/(q'-q)\le e(J).
\]
Indeed the potential of the probability on $H$ is constant on all of $H$. On $[u,v]$ the unnormalized density is $[(x^2-u^2)(v^2-x^2)]^{-1/2}$, by the zero principal value of the arcsine transform in $x^2$. Its mass is $\K(1-u^2/v^2)/v$. Integrating its potential derivative from 0 to $u$ gives level $2\pi\K(u^2/v^2)/v$. Taking the limit proves
\begin{equation}\label{slope}
 S_z'(q)=2\pi\K(u_q^2/v_q^2)/\K(1-u_q^2/v_q^2)>0 .
\end{equation}
At separation the constrained probabilities $\rho_q/q$ converge to the unconstrained equilibrium on $X$ as $q\downarrow0$: truncate its density and renormalize to obtain competitors. Full support forces $I_q$ to expand to $X$ (the saturated pieces have mass at most $q$). Hence $S_z'(0)=\tau$.

\subsection{An endpoint parametrization}\label{param}
Scale all physical lengths by $1/z(1)$, which leaves the matrix unchanged, and use $g$ for the rescaled density. Put $c=z(0)/z(1)$ in the original units, $A=u_q^2$, $D=v_q^2$ in the new units, $r=\sqrt{A-c^2}$, $\eta=\sqrt{1-D}$, $w(v)=g(\sqrt v)$. Define
\[
 B_-(t)=\frac{w(A-t^2)}{\sqrt{D-A+t^2}},\qquad
 B_+(t)=\frac{w(D+t^2)}{\sqrt{D-A+t^2}} .
\]
If $f$ is the density of $\rho_q$, set $W(Z)=\int_{c^2}^1 f(\sqrt v)\dd v/(Z-v)$ and $R(Z)=\sqrt{(Z-A)(Z-D)}\sim Z$. On the free interval the two boundary values of $W$ sum to zero by differentiation of the level. Thus $W/R$ has jumps only on $J=[c^2,A]\cup[D,1]$. The endpoints of the band have integrable inverse square root singularities in the quotient. Cauchy's formula gives
\[
 W(Z)=R(Z)\int_J\frac{w(v)\dd v}{R(v)(Z-v)} .
\]
Vanishing of the constant at infinity and the coefficient $M$ of $1/Z$ give
\begin{align}
 \int_0^r B_- &=\int_0^\eta B_+ ,\label{balance}\\
 M&=2\int_0^r t^2 B_-(t)\dd t+2\int_0^\eta(D-A+t^2)B_+(t)\dd t .\label{moment}
\end{align}
In the second line we subtracted $A$ times the zero balance. The balance determines $\eta$ locally near zero by scaling both integration variables to $[0,1]$. Its linear part is $(rg(c)-\eta g(1))/\sqrt{1-c^2}$. At contact use $w(r^2(1-t^2))=g(r\sqrt{1-t^2})$ to obtain a one-sided analytic expansion. The physical branch approaches $(0,0)$ since both saturated masses tend to zero.

For use away from zero, we justify differentiating the balance. Temporarily let $A,D$ vary independently in the integral formula for $W$, with constant term $\beta=\int_J w(v)\dd v/R(v)$ at infinity. On the balanced branch put
$H_*(v)=(w(v)-f(\sqrt v))/\sqrt{(v-A)(D-v)}$.
The soft edges give $H_*(A),H_*(D)>0$. Locally at either edge, $W=\mp i\pi w+\pi H_*R$ in the upper and lower half-planes. Indeed, after removing the indicated analytic term and dividing by $R$, the two traces agree across both adjacent intervals. The resulting analytic coefficient depends smoothly on the endpoints, as is seen by the substitutions $v=A-t^2,D+t^2$ in the adjacent integrals. Thus $R\partial_A W$ is entire, at most linear, vanishes at $D$ and takes the value $-\pi H_*(A)(A-D)/2$ at $A$. The analogous calculation at $D$ gives
\[
 R\partial_AW=-\tfrac\pi2 H_*(A)(Z-D),\qquad
 R\partial_DW=-\tfrac\pi2 H_*(D)(Z-A).
\]
Comparison at infinity yields $\partial_D\beta=-\pi H_*(D)/2\ne0$. Along $\beta=0$ we have $\dd D/\dd A=-H_*(A)/H_*(D)$, so the balance indeed gives a smooth branch.

We record a useful differentiation rule. At fixed $r>0$ the jump on a saturated interval is independent of $r$, while the sum of boundary values vanishes on the free interval. Near a band endpoint $W$ is an analytic term plus the square root times an analytic term: subtract $w(Z)$ in the adjacent integral and integrate the constant numerator, or substitute $v=A-t^2,D+t^2$. The coefficients vary smoothly for separated endpoints. The derivative is at worst inverse square root there and regular at the fixed physical endpoints. Thus $R\partial_rW$ is entire and equals $M'$ at infinity. Taking the jump gives density derivative $M'/(\pi\sqrt{(x^2-A)(D-x^2)})$ on the band and zero elsewhere. There are no endpoint atoms since the densities agree there. Integrate this derivative for the mass and use the conductor computation for the level $s=S_z(q)$:
\begin{equation}\label{der}
 q'=\frac{M'}{\pi\sqrt D}\K(1-A/D),\qquad
 s'=\frac{2M'}{\sqrt D}\K(A/D).
\end{equation}
One may evaluate the potential at a fixed common interior point when differentiating. For $c>0$, $M'(0)>0$ by \eqref{moment}, giving $S_z(q)=\tau q+O(q^2)$.

At contact $g(0)=C_z/8$, $\eta=rg(0)/g(1)+O(r^2)$ and $M=2rg(0)+O(r^2)$ with differentiated expansions. Hence $s=2\pi g(0)r+O(r^2)$. Since $\K(h)=\pi/2+O(h)$ and $\K(1-h)=\log(4/\sqrt h)+O(h|\log h|)$, division in \eqref{der} and integration give
\begin{equation}\label{small}
 Q_z'(s)=\pi^{-2}\log(\pi C_z/s)+O(s),\qquad
 Q_z(s)=\frac{s}{\pi^2}\log(e\pi C_z/s)+O(s^2).
\end{equation}

\section{The top and the transition at contact}
At bounded phase an absolute comparison suffices. Beyond that range the level can be smaller than every fixed power of $1/n$. We then bound the same index from both sides using different sets of zeros.

\subsection{Bounded phase}
Let $P(x)=v_x\otimes v_x$ on $L^2(0,\infty)$, $v_x(t)=e^{-xt}$. The nonzero spectrum of $\sum d_i P(x_i)$ is that of $K_n$. If $z(0)>0$, midpoint quadrature approximates $\int_XP(x)\dd x$ in trace norm to $O(n^{-2})$, since two trace derivatives are bounded. Its nonzero levels are $\mu_k>0$ by Laplace uniqueness. This proves the fixed-index assertion using Section~\ref{param} and Stirling's formula.

At contact set $y(u)=nz(u/n)/z'(0)$ and $m$ equal to the nearest integer to $y(n)$. Dilation gives the same spectrum for the midpoint sum of $y'P(y)$ on $[0,n]$. Compare it with that of $P(u)$ on $[0,m]$, the Hilbert spectrum. Differentiation of the rank-one factors gives $\|P^{(h)}(u)\|_1\le C_h u^{-1-h}$ in trace norm. On the common interval $D_1=y'P(y)-P(u)$ satisfies
\[
 \|D_1\|_1\le C/n,\qquad \|D_1''\|_1\le C/(nu^2).
\]
Indeed $y\asymp u$, $y-u=O(u^2/n)$, $y'-1=O(u/n)$ and $y^{(h)}=O(n^{1-h})$ for $h=2,3$. Use the third derivative to compare $P''(y)$ with $P''(u)$. Use the first bound on the first cell and sum the second bound elsewhere. Outside the common interval the remaining second derivative is $O(n^{-3})$. The difference of the integrals is $\int_m^{y(n)}P(x)\dd x=O_1(n^{-1})$: cut both off at $\eps$ first, as the discarded discrepancy is $O_1(\eps/n)$. Neither integral separately converges in trace norm at zero. The two spectra padded with zeros differ by $O(1/n)$ in supremum norm.

By \cite[Theorem 1.1, (1.4)]{upper} at $\alpha=1$, for $k\le A_0\log n$ the Hilbert levels are $\pi\sech(\pi a_H)+O_{A_0,z}(1/n)$ with $a_H$ the bounded root of $a_H\log(C_z n)+\gamma(a_H)=k\pi$. Rounding $m$ changes the logarithm by $O(1/n)$. If $H_n$ denotes the left side of \eqref{phase}, then by \eqref{small}
\begin{align}
 H_n(a)&=a\log(C_z n)+\gamma(a)-\pi/2+O(a^2/n),\label{H}\\
 H_n'(a)&=\log(C_z n)+\gamma'(a)+O(a/n).
\end{align}
The singular logarithms cancel. On bounded intervals the derivative is at least $\frac12\log n$ eventually, so $|a-a_H|\le C a_H^2/(n\log n)$. These model levels stay bounded away from zero for fixed $A_0$. Since $\log R_{n-k}=O(1/n)$ this proves the claimed relative estimate for this branch.

\subsection{The small occupied density}
Assume $k/\log n\to\infty$ and $k/n\to0$. In this section $nq=k+O(1)$ is integral and we use the scaled coordinates of Section~\ref{param} with $c=0$. Then $m=nr\to\infty$ by \eqref{small} and $q\asymp r\log(1/r)$. Also $n|S_z(q)-S_z(\ell/n)|=o(1)$ by \eqref{slope}. On $A<v<D$, put $l=v-A$, $h=D-v$. The jump formula yields
\begin{equation}\label{dens}
 f(\sqrt v)=\frac{2\sqrt{lh}}\pi
 \left(\int_0^r\frac{B_-(t)}{l+t^2}\dd t+
 \int_0^\eta\frac{B_+(t)}{h+t^2}\dd t\right).
\end{equation}
For $l\le(D-A)/2$ the second contribution is $O(r\sqrt l)$ with derivative $O(r/\sqrt l)$. For $l\le r^2$ replacing $B_-(t)$ by $B_-(0)$ costs $O(\sqrt l)$ with derivative $O(1/\sqrt l)$ since $|B_-(t)-B_-(0)|\le Ct^2/r$. The main term is $2g(r)\sqrt{h/(D-A)}\arctan(r/\sqrt l)/\pi$. Consequently $g-f\asymp\sqrt l/r$ there. For $l\ge r^2$ up to mid-band, $f\asymp r/\sqrt l$, $|\partial_l f|\le Cr/l^{3/2}$ and $g-f\asymp1$: use the arctangent on $l\le C_0r^2$, then increase $C_0$. The right half has the reflected estimates with $h,\eta$ since $B_+(t)-B_+(0)=O(t^2)$. These bounds include one-sided integrable derivatives at the transitions.
For some fixed small $c_0>0$,
\begin{equation}\label{gap}
 S_z(q)-2Gf(x)\ge c_1r\qquad(0<x<c_0r).
\end{equation}
Indeed the integral up to $2r$ is at most $Cx(1+\log(2r/x))$, the rest at most $Cx\int_{2r}^1 f(y)\dd y/y=O(x)$, while $S_z(q)\asymp r$.

\subsection{Midpoint products on a shrinking band}
For $a_0=f,g-f,g$ put $V_{a_0}(x)=n\int_0^x a_0(t)\dd t$ and let $B_{a_0}$ be the product of $(x-y)/(x+y)$ over the mass midpoints $V_{a_0}(y)=i+1/2$. Here the subscripts denote densities. At grid nodes we need
\begin{align}
 |B_{a_0}(x)|e^{nGa_0(x)}&\le C,\qquad
 d_i|B_g'(x_i)|e^{nGg(x_i)}\asymp1,\label{rough}\\
 |B_{a_0}(x)|e^{nGa_0(x)}&=2|\cos(\pi V_{a_0}(x))|+o(1),\quad
 d_i|B_g'(x_i)|e^{nGg(x_i)}=2\pi+o(1).\label{sharp}
\end{align}
The second line holds along every sequence $x/r\to\infty$, $x\to0$ (with $x=x_i$ for the derivative).

\begin{proof}
In log coordinates $y=\log x$, with observation point $y_0$, the logarithm to be integrated is $J(y-y_0)=\log|\tanh((y-y_0)/2)|$. In the mass variable $v=V_{a_0}(e^y)$, $dv/dy=W=n e^y a_0(e^y)$. The midpoint discrepancy is at most one, so cutting $J$ off smoothly outside $|y-y_0|\le {\mathsf W}+1$, unchanged up to ${\mathsf W}\ge2$, costs $O(e^{-{\mathsf W}})$ by variation. On any fixed enlarged window, \eqref{dens} gives the following comparisons, with constants allowed to depend on ${\mathsf W}$.
\begin{itemize}
\item Far to the left of $\log r$, $W\asymp nx$ for $f,g$ and there are no holes. Between the transitions it is comparable to $m$ for $f$ and $nx$ for the other two.
\item Near $\log r$ it is comparable to $m$ for $f,g$ and to $m\min(1,\sqrt u)$ for holes at distance $u$ to the right.
\item Near the right end it is comparable to $m/(r+\sqrt u)$ for $f$ at distance $u$ from zero in log coordinates, and to $n\sqrt u/(r+\sqrt u)$ for holes at distance $u$ to the left of $\log\sqrt D$. For $g$ it is comparable to $n$.
\end{itemize}
On doubled distance intervals $[u,2u]$ the variation is at most a constant times the indicated size, by the derivative bounds just proved. Integrating the profiles shows that mass up to $u$ is comparable to $uW(u)$, and mass ratios for $u_2\ge u_1$ lie between constant multiples of $(u_2/u_1)^{1/2}$ and $(u_2/u_1)^{3/2}$. Thus for inverse distance $Y(v)$ from a support end, $Y'\asymp Y(v)/v$ on $[v,2v]$ with variation $O(Y(v)/v)$. These comparisons are local. Apply them to finite cells in the window enlarged to $|y-y_0|\le {\mathsf W}+2$, treating bounded $nx$ separately below. When $nx\to\infty$, any cell meeting the cutoff lies in that enlarged window eventually. Otherwise a fixed length of support inside it would have mass at most one, contrary to the profiles above and $m\to\infty$. In this window adjacent equal-mass intervals have comparable lengths. A relative mass fraction $t$ has length fraction between $ct^2$ and $Ct^{2/3}$, by the same power bounds starting at any point, or by comparability away from the end.

Project the observation point onto the support and denote its mass coordinate by $v_0$. On the bounded number of cells within three of $v_0$, subtract the logarithm of the nearest cell width in $y$ plus distance to the support (the sum is inside the logarithm). The remaining logarithm is bounded above and its integral bounded below by the length fraction estimate. At a midpoint of $g$ remove the vanishing factor and replace its logarithm by $\log(d_i/(2x_i))$, which differs from the subtracted term by $O(1)$. For bounded $nx$ the first cell reaches $-\infty$ in $y$; use $nx$ as coordinate on the bounded number of cells meeting the window. The node is bounded away from zero in this coordinate, and the logarithm is uniformly integrable.

On $R\le|v-v_0|\le2R$, $R\ge 2$, the sum of absolute midpoint errors is $O(1/R)$ away from a support end. Indeed if the inverse derivative has size and variation $O(M)$ and is comparable to $M$, the distance is at least $cRM$ by adjacent interval comparability. The variation of the composed derivative is then $O(1/R)$ by $|J^{(i)}(u)|\le C|u|^{-i}$ for $i=1,2$. This bounds the sum of errors on unit cells by subtracting their linear terms. Within mass distance $R/4$ of an end, subdivide that distance into dyadic $[s,2s]$, $s\ge1$. The distance in $y$ is at least $cY(R)$, and the derivative variation is at most
$CY(s)/(sY(R))\le C(s/R)^{2/3}/s$.
The end cell costs $O(R^{-2/3})$ by direct variation. The remaining pieces use the preceding interior bound with enlarged cells at subdivision points. Thus the total per annulus is $O(R^{-2/3})$, summable over dyadic $R$. This proves \eqref{rough}, including the derivative lower bound since every other midpoint is at mass distance at least one.

In the central region the local mass tends to infinity and $|W'|\le C W$. On any fixed number of neighboring cells replace $y-y_0$ by $(v-v_0)/W(y_0)$ with relative error $o(1)$, including the derivative at zero. Let $n$ grow, then the number of cells grow, then ${\mathsf W}$ grow, using the summable errors above. For the remaining straight logarithm on $[-M,M]$ with phase $u=v_0\bmod1$, the midpoint product is
$\Gamma(M+1/2-u)\Gamma(M+1/2+u)|\cos\pi u|/\pi$.
Dividing by the exponential of the integral and using Stirling gives $2|\cos\pi u|$, uniformly after removing a possible zero factor. The derivative at a zero gives $2\pi$ since $d_i V_g'(x_i)=1$.
\end{proof}

\subsection{Two bounds for the same index}
Use the Hardy space of the right half-plane with boundary measure $dt/(2\pi)$ and kernel $1/(z+x)$ at $x>0$. Let $\mathcal A F=(\sqrt{d_i}F(x_i))_i$, so $\mathcal A\mathcal A^*=K_n$. A finite Blaschke product of degree $h$ maps the space isometrically onto a subspace of codimension $h$, by successive division at the zeros. Introduce an auxiliary product $P$ of fixed degree $p$ with positive real zeros.

For an upper bound choose $nq=k-1-p$ and restrict to $B_f P H^2$. The min--max principle gives
\[
 e^{nS_z(q)}\lambda_k\le\|\mathcal A^*\operatorname{diag}(b_i)\mathcal A\|,\qquad
 b_i=e^{nS_z(q)}|B_f(x_i)P(x_i)|^2 .
\]
On either saturated interval a grid node is a zero of $B_f$ by counting mass from the nearest endpoint. Elsewhere $2Gf=S_z(q)$, so $b_i\le C|P(x_i)|^2$.

For a lower bound choose $nq=k+p$. Write $B=B_g/(B_{g-f}P)$ and let $y_h$ be all zeros of the denominator, counted with multiplicity. Use the $k$-dimensional space
\[
 F(z)=p_{k-1}(z)\prod_h(z+y_h)/\prod_i(z+x_i),\qquad \deg p_{k-1}<k .
\]
On the boundary $|B|=1$. The proper fraction $F/B$ has possible simple poles at $x_i$ with residues $F(x_i)B_{g-f}(x_i)P(x_i)/B_g'(x_i)$, also valid at cancellations. The boundary Gram matrix of $(it-x_i)^{-1}$ is $(1/(x_i+x_j))$. Bounding the squared norm of the partial fraction sum in terms of $\|\mathcal AF\|^2$ gives
\[
 e^{nS_z(q)}\lambda_k\ge\|\mathcal A^*\operatorname{diag}(b_i)\mathcal A\|^{-1},\qquad
 b_i=e^{-nS_z(q)}\frac{|B_{g-f}(x_i)P(x_i)|^2}{d_i^2|B_g'(x_i)|^2}.
\]
Now $b_i\le C|P(x_i)|^2\exp(n(2Gf(x_i)-S_z(q)))$, exponentially small in $m$ for $x_i<c_0r$ by \eqref{gap}.

For either choice Schur's test with vector $\sqrt{b_i d_i/x_i}$ after deleting zero rows bounds the norm by
\[
 \sup_y\sum_i b_i(d_i/x_i)J_0(y-\log x_i),\qquad J_0(v)=1/(2\cosh(v/2)).
\]
The unweighted sum is bounded since each unit log interval has bounded mass $\sum d_i/x_i$. First discard distances greater than $T$ at cost $O(e^{-T/2})$. On $[e^{\mathsf W}r,e^{-{\mathsf W}}]$ discard $|P|^2\le1$ for this upper estimate. By \eqref{sharp} the two remaining weights are respectively
$4\cos^2(\pi V_f(x_i))$ and $\pi^{-2}\sin^2(\pi V_f(x_i))$ up to errors vanishing as $n$ and then ${\mathsf W}$ grow, by the sequential form of \eqref{sharp}. Here $V_g(x_i)=i+1/2$.

On each central unit interval $W_f\asymp m$, $|W_f'|\le Cm$. The double-frequency integral against a translate of $J_0$ is $O(1/m)$ by integration by parts. Its quadrature error is $O((1+m)/(nx_{\min}))$ by variation and replacing $d_i/x_i$ by log cell lengths. This is $O(e^{-{\mathsf W}})$ for large $m$. Only $2T+2$ intervals matter. On $[c_0r,e^{\mathsf W}r]\cup[e^{-{\mathsf W}},1]$ enforce $|P|^2\le\eps$ by repeated zeros at the two geometric centers: each modulus on its interval of log length $h$ is at most $\tanh(h/4)$. Choose $T$, then ${\mathsf W},\eps$, then the multiplicities, then $q$ and the centers. No degree depends on $n$. Since $\int J_0=\pi$, the limiting upper bounds on the norms are $2\pi$ and $1/(2\pi)$ respectively. The bounded index shifts cost $o(1)$ in the exponent. We have proved
\begin{equation}\label{match}
 \log\lambda_k=\log(2\pi)-E+o(1)
\end{equation}
throughout this transition, with no lower bound on the rate of divergence of $k/\log n$.

\section{The separated upper transition}\label{separ}
Here $k\to\infty$, $q=k/n\to0$. We compare sums with the same number of particles, so that a common constant cancels in the next difference. A direct approximation of the matrix in operator norm would not suffice.

\subsection{A discrete deformation}
\begin{resultbox}
Along either deformation below, the empirical probability concentrates at the constrained minimizer. For each fixed tolerance the probability in \eqref{conc} is exponentially small in $k^2$, uniformly along the paths as $k\to\infty$ and $k/n\to0$.
\end{resultbox}
\begin{proof}
For a symmetric analytic function $H$ set
\[
 Z_k(H)=n^{-k}\sum_{|I|=k}\Vd(t_I)^2
 \exp\Big(\sum_{u,v\in t_I}H(u,v)\Big),\]\[
 \mathcal E_H(\nu)=-\iint(\log|u-v|+H(u,v))\dd\nu(u)\dd\nu(v).
\]
The diagonal in the exponent is included. First deform $H=0$ to the log divided difference of $z$ using $x_s(t)=(1-s)(1+t)+sz(t)$ in place of $z$. Then subtract $s\log(z(u)+z(v))$, $0\le s\le1$. Uniform analyticity follows by compactness. At the end Cauchy's determinant gives $Z_k(H)=e_k(K_n)$ exactly. Write $\mu=\mu_{H,q}$ for the minimizing probability with density at most $1/q$ (no cap at zero), $F_H(q)=q^2\mathcal E_H(\mu)$. Uniqueness follows in the physical coordinate from positivity on neutral charges of the log energy and the Green energy. For the log kernel this follows by regularization of the Fourier integral with weight $1/|\xi|$. On the second path the energy is their convex combination.

At zero cap parameter the first path gives the arcsine probability $\omega$ in the physical coordinate. On the second path the probability in that coordinate satisfies
\[
 \mu=(1-s)\omega+s\int\omega_{-y}\dd\mu(y),\qquad
 \dd\omega_{-y}(x)=\frac{\sqrt{(z(0)+y)(z(1)+y)}}{x+y}\dd\omega(x).
\]
The continuous self-map has a fixed point by compact convexity. The arcsine transform gives mass one and principal value $1/(x+y)$ for the transform of $\omega_{-y}$ at $x$. Thus the potential is constant, proving the assertion. Back in $t$ the density is $\psi(t)/(\pi\sqrt{t(1-t)})$ with $\psi$ uniformly positive and analytic. Put
\[
 P(w)=w(w-1),\quad C\nu(w)=\int\frac{\dd\nu(t)}{w-t},\qquad
 \mathcal M\nu=C\nu+\int H_1(w,t)\dd\nu(t).
\]
Here $C$ denotes a Cauchy transform locally. By the jump and zero boundary average, $\mathcal M\mu_{H,0}=\psi/\sqrt P$ near the cut, with $\sqrt P\sim w$.

Under the normalized sum let $\nu$ be the empirical probability. On a fixed enclosing ellipse $\Gamma$ close to the cut,
\begin{equation}\label{conc}
 \Pr(\|C(\nu-\mu)\|_{H^1(\Gamma)}>\eps)\le e^{-c_\eps k^2}.
\end{equation}
Indeed take any convergent subsequence of path parameters and fractions. Truncate $\log|u-v|$ below at $-A$ for an upper bound, losing $A/k$ after division by $k^2$, as the total basic weight is at most one. Node counting gives the cap at a positive limiting fraction. Send $A$ to infinity. For a lower bound use a bounded density with strict slack, obtained by mixing with the uniform law at positive fraction, or truncating and renormalizing the zero-fraction density. Its mid-quantiles have spacings at least $c|i-j|/k$. At positive fraction round them to nodes, using slack and $k\log n=o(k^2)$. At zero fraction allow an interval of radius $c/(4k)$ around each, containing at least $c'n/k$ nodes. Thus even for arbitrarily large $n/k$ the loss is $O(k\log k)$. Pairs of rank distance below $\delta k$ contribute at most $O(\delta(1+|\log\delta|))$ to the normalized singular part. This proves convergence of minima by the same approximation, and concentration by uniqueness and continuity of the transform and its derivative. It also gives $n^{-2}\log Z_k\to-F_H(q_0)$ at fixed limiting fraction $q_0\in(0,1)$.
\end{proof}

\subsection{The equation and its inverse}
\begin{resultbox}
For all sufficiently small $q\ge0$, the linearized operator $\mathcal A_q$ below maps exterior $H^1$ traces of order $O(w^{-2})$ isomorphically onto those of order $O(w^{-1})$. Its inverse is uniformly bounded along both paths. The equilibrium transform on the contour is analytic in $q^2$ near zero.
\end{resultbox}
\begin{proof}
Set $h=1/n$, $\nabla_h f(w)=f(w+h/2)-f(w-h/2)$. Tilt by $\exp\sum_u f(u)$ and write
\[
 B(w)=\prod_u\frac{w-u+h/2}{w-u-h/2}
 \exp\left(\sum_u \nabla_h H(w,u)+\nabla_h f(w)/2\right).
\]
Then $P\,\EE_f(B+B^{-1})$ is holomorphic inside $\Gamma$ for tilts analytic on a slightly larger region. At an internal pole pair configurations differing by moving one particle from $w-h/2$ to $w+h/2$. The squared distance ratios are precisely the Vandermonde weight ratio, and symmetry combines the self terms into $H(+,+)-H(-,-)$. The residues cancel. An occupied neighbor kills the residue and $P$ kills the two end poles. This argument also works with unnormalized weights.

Let $\Pi$ project onto the exterior Cauchy part vanishing at infinity. At zero tilt, on the contour $\log B=q(\mathcal M\nu+h^2B_h\nu)$ by centered expansion, with $B_h$ uniformly bounded on probabilities in $H^1$. Set $\Phi_q(x)=2(\cosh(qx)-1)/q^2$, $\Phi_0(x)=x^2$. The projected equation and concentration at each fixed fraction imply
\[
 Y=\Pi[P\Phi_q(\mathcal M\nu+h^2B_h\nu)],\qquad \EE Y=0,\qquad
 \Pi[P\Phi_q(\mathcal M\mu)]=0.
\]
The last identity holds for all small real $q$ by approximation.

For exterior $H^1$ traces $U=C\chi=O(w^{-2})$ use contour integration against $U(t)\dd t/(2\pi i)$ for the smooth part of $\mathcal M\chi$. The derivative
\[
 \mathcal A_qU=\Pi[P\Phi_q'(\mathcal M\mu)\mathcal M\chi]
\]
maps into exterior traces $O(w^{-1})$. At zero its principal part is $2\Pi[\psi\sqrt P U]$. Multiplication by $\sqrt P$ is an isomorphism between the two decay spaces and projected multiplication by $2\psi$ has inverse projected multiplication by $1/(2\psi)$, since interior terms stay interior. Take $\Gamma$ close enough that $\psi$ has no zeros inside, uniformly on the paths. The remaining integral is compact by analyticity. The projection is bounded on $H^1$ by the circle projection plus a smooth kernel in a smooth parametrization.

If $\mathcal A_0U=0$, $\psi\sqrt P \mathcal M\chi$ extends holomorphically across the interior. Hence $U$ continues to the cut with at worst inverse square root endpoints, and its jump represents a neutral density. The boundary average of $\mathcal M\chi$ vanishes, making the potential constant. Integrating this constant potential against the conjugate neutral charge gives zero Hermitian energy. The inverse square root singularities are integrable against the logarithmic kernel in the double integral. By real symmetry,
\[
 0=\mathcal E_H(\chi,\bar\chi)
   =\mathcal E_H(\Re\chi)+\mathcal E_H(\Im\chi),
\]
where the two-argument notation denotes polarization. Strict positivity on real neutral charges forces both parts to vanish. Fredholm inversion and compactness of the paths give a uniform inverse. The implicit function theorem in the $H^1$ algebra now gives analyticity of $C\mu$ in $q^2$ near zero: center the variable at $C\mu_{H,0}$ and use weak convergence to select the local solution. The inverses remain uniformly bounded. Smooth energy differences obtained by integrating the path derivative are thus analytic near zero.
\end{proof}

\subsection{Two moments with no rate assumption}
\begin{resultbox}
Let $U=kC(\nu-\mu)$ on $\Gamma$ and $X_1=\|U\|_{H^1}$. Then $\EE X_1^2+\EE X_1^4=O(1)$. Both $\EE(U\otimes U)$ and $k\EE U$ have limits uniform along the paths as $k\to\infty$, $k/n\to0$.
\end{resultbox}
\begin{proof}
Put $\chi=k(\nu-\mu)$, $U=C\chi$, $X_1=\|U\|_{H^1}$. Taylor expansion gives
\begin{equation}\label{err}
 kY=\mathcal A_qU+\mathcal R,\qquad
 \|\mathcal R\|\le C(X_1^2/k+kh^2).
\end{equation}
Deterministically $X_1\le Ck$. To bound its correlations, take $f(t)=\sum_i s_i/(v_i-t)$ with $v_i\in\Gamma$. Use a smaller fixed ellipse for the projection and evaluate its exterior result on $\Gamma$. Multiply the tilted identity by its normalization and center the tilt at $k\mu$. Differentiate once in each of $b$ distinct parameters at zero. After subtracting the constant 2 before projection, the term with no explicit tilt derivatives is $\EE[kY\prod_i U(v_i)]$. The other terms, indexed by nonempty $I$ of size $r$, are
\[
 \EE\left[\Pi\left(P k\Phi_q^{(r)}(\mathcal M\nu+h^2B_h\nu)
 \prod_{i\in I}\frac{1}{2k((v_i-w)^2-h^2/4)}\right)
 \prod_{i\notin I}U(v_i)\right].
\]
Their sum with the first term is zero. The contour in the term without explicit derivatives can be moved back since that integrand has no tilt poles. In the remaining terms the projected factor has projective tensor norm at most $C_b k^{1-r}$ in the $H^1$ variables of the output and the $v_i$ in $I$. Indeed under the Cauchy integral it is a simple tensor of the output kernel and separate difference quotients. Each norm is bounded by contour separation with the displayed powers of $k$. The projective norm, rather than just the Hilbert tensor norm, permits taking paired inner products. The pointwise identities hold as tensor identities by Fourier expansion on the ellipses.

We spell out the single derivative ($b=1$). Write $Z=\mathcal M\nu+h^2B_h\nu$ locally. The tilt $s/(v-t)$ adds $s/[2k((v-w)^2-h^2/4)]$ to $Z$ since $q=kh$. Its weight, centered before differentiation, has derivative $U(v)$. Thus
\[
 \EE[(\mathcal A_q U+\mathcal R)\otimes U]=-\EE J,\qquad
 J(\cdot,v)=\Pi\left[\frac{P(w)\Phi_q'(Z(w))}{2((v-w)^2-h^2/4)}\right].
\]
On the inner ellipse, $Z$ is bounded deterministically. In the Cauchy representation of $J$ the output kernel and the factor depending on $v$ have uniformly bounded $H^1$ norms on the outer ellipse because the contours are a fixed distance apart. Integration over the inner ellipse therefore bounds the projective norm of $J$ by a constant. This also bounds the projective norm after applying $\mathcal A_q^{-1}$ to its first factor.

Use the real Hilbert space of conjugation-symmetric traces and extend its pairing bilinearly. Contraction sends $U\otimes U$ to $X_1^2$ and has norm at most one on the projective tensor product. Applying the inverse and contracting now gives
\[
 \EE X_1^2\le C+C\EE(\|\mathcal R\|X_1)
 \le C+Ck^{-1}\EE X_1^3+Ckh^2\EE X_1.
\]
On $X_1\le\eps k$ the cubic term is bounded by $C\eps\EE X_1^2$. On its complement the deterministic bound and \eqref{conc} give $O(k^2 e^{-c_\eps k^2})$. The last term costs at most $\tfrac14\EE X_1^2+C(kh^2)^2$. Taking $C\eps<1/4$ proves the second moment bound.

For three derivatives, pair the inverse output with the first test variable and contract the two remaining variables. Each nonempty set of explicit derivatives contributes at most $C k^{1-r}\EE X_1^{3-r}$, since the remaining $3-r$ factors are copies of $U$. For $b=1,3$ we thus obtain
\[
 \EE X_1^{b+1}\le C_b(1+\EE X_1^{b-1}+k^{-1}\EE X_1^{b+2}+kh^2\EE X_1^b).
\]
On $X_1\le\eps k$ absorb the third term by choosing $C_b\eps<1/4$. Outside, \eqref{conc} bounds it by $O(k^{b+1}e^{-c_\eps k^2})$. Young's inequality absorbs the last term at cost $O((kh^2)^{b+1})$. Thus the second and fourth moments are bounded in that order.

At $b=1$ the remainder paired with $U$ is $O(1/k+kh^2)$ in mean norm. The explicit derivative term tends in projective norm to $\Pi[P(w)\mathcal M\mu_{H,0}(w)/(v-w)^2]$ by concentration on the smaller ellipse and $\Phi'_0(x)=2x$. Hence $\EE(U\otimes U)$ has a limit, the negative inverse applied in the output variable. Expanding $\EE Y=0$ once more gives
\[
 \mathcal A_q(k\EE U)=-\tfrac12\Pi[P\Phi_q''(\mathcal M\mu)\EE (\mathcal M\chi)^2]+o(1).
\]
The remainder is $O(\EE X_1^3/k+k^2h^2)=o(1)$. Thus $k\EE U$ has a limit too, uniformly along the paths by taking convergent parameter subsequences.
\end{proof}

\subsection{Absolute normalization and extraction}\label{extract}
\begin{resultbox}
For separated intervals and $1\ll k\ll n$, both the ratio $r_k=e_k(K_n)/e_{k-1}(K_n)$ and the level $\lambda_k$ equal $2\pi e^{-E}(1+o(1))$.
\end{resultbox}
\begin{proof}
Differentiation in the path parameter, using the minimizing measures on both sides to differentiate the minimum, gives
\[
 \partial_s(\log Z_k+n^2F_H)=2k\dot H[\mu,\EE\chi]+\EE\dot H[\chi,\chi].
\]
Both terms converge by the two contour moments. Integration yields
$\log(Z_k(H)/Z_k(0))=-n^2(F_H-F_0)(q)+c_H+o(1)$ with the same constant for all sequences. The symmetric difference about $\ell/n$ of the analytic energy difference, multiplied by $n^2$, differs from $n$ times its derivative by $O(1/n)$.

At $H=0$ the adjacent ratio is the squared monic norm of degree $p=k-1$,
\[
 \mathfrak h_p=\frac{\prod_{j=1}^p(1-j^2/n^2)}{(2p+1)\binom{2p}p^2}.
\]
Indeed on integers take $W(i)=i^{\underline p}(i-n)^{\underline p}$, with falling powers. The $p$-th forward difference divided by $(2p)!/p!$ is monic. Summation by parts $p$ times has zero boundary terms, gives orthogonality, and testing against $i^p$ gives $(-1)^p(p!)^2\sum W(i)/(2p)!$. Vandermonde convolution gives $\sum_{i=0}^{n-1}(-1)^p W(i)=(p!)^2\binom{n+p}{2p+1}$. Scale by $n^{-2p-1}$. Summing log norms at fixed fraction gives $F_0'(q)=q\log16-\int_0^q\log(1-t^2)\dd t$ by the free energy limit. Stirling and midpoint summation over the product (the omitted half cell at zero costs $O(n^{-2})$) give
\begin{equation}\label{ratio}
 \log r_k=\log(2\pi)-E+o(1),\qquad r_i=e_i(K_n)/e_{i-1}(K_n).
\end{equation}

Here and in the middle, $r_{k+i}/r_k\to t^i$ for each fixed integer $i$, with $t=\exp(-S_z'(q_0))\in(0,1)$, $q_0=\lim k/n$. For separation at zero use $S_z'(0)=\tau$. On compact annuli
\[
 \frac{\det(1-wK_n/r_k)}{e_k(K_n)(-w/r_k)^k}
 \longrightarrow\sum_{i\in\mathbb Z}(-w)^it^{i(i+1)/2}
 =\prod_{i\ge1}(1-t^i)(1-wt^i)(1-w^{-1}t^{i-1}).
\]
Indeed fixed coefficients converge by the ratios, and Newton monotonicity bounds the tails by geometric series starting at sufficiently distant fixed indices. The equality is Jacobi's triple product. Winding numbers on radii between $t$ and 1 and between 1 and $1/t$ are $-1$ and 0. Adding back the pole of order $k$ identifies the enclosed annular zero as $r_k/\lambda_k$, which tends to 1. This proves \eqref{match} for the separated transition.
\end{proof}

\section{Moving fractions in the interior}\label{mid}
Fix any sequence $k/n\to q_0\in(0,1)$. The number of holes $m=n-k$ may differ from $n(1-q_0)$ by an unbounded amount. We transfer a single fixed-field constant using a bound on its derivative. This avoids assuming that an asymptotic expansion for each fixed field has a uniform remainder.

\subsection{Complementary minors and quadrature}
\begin{resultbox}
For $m=n-k$ with $m/n\to\bar q_0\in(0,1)$, the logarithmic quadrature formula \eqref{quad} holds with the same limiting additive constant at $m$ and $m+1$.
\end{resultbox}
\begin{proof}
Write ${\bar q}=m/n$, ${\bar q}_0=1-q_0$, $\nu_{\bar q}=\eta_{\bar q}/{\bar q}$. Cauchy's determinant and the complementary minor identity give
\begin{align}
 \frac{e_{n-m}(K_n)}{\det K_n}&=e_m(K_n^{-1})=(4\pi^2)^{-m}
 \sum_{|I|=m}\prod_{i\in I}\frac{v_i}{2x_i}
 \prod_{i<h\in I}\left(\frac{x_i-x_h}{x_i+x_h}\right)^2,\label{inverse}\\
 v_i&=\frac{4\pi^2}{d_i}\left(2x_i\prod_{h\ne i}\frac{x_i+x_h}{|x_i-x_h|}\right)^2.\nonumber
\end{align}
On interior compact intervals,
\[
 \log(v_i/d_i)=nV(x_i)+\mathfrak r(t_i)/n+O(n^{-3}),\quad
 12\mathfrak r(t)=t^{-1}+(1-t)^{-1}-h_s(t,1)+h_s(t,0),
\]
where $h(t,s)=\log((z(t)+z(s))(t-s)/(z(t)-z(s)))$. Indeed separate $-\log|t-s|$, use $\prod_{h\ne i}|t_i-t_h|=n^{1-n}i!(n-1-i)!$ and Stirling at half steps, then midpoint Euler--Maclaurin on $h$, subtracting its diagonal. Globally $\log v_i=nV(x_i)+O(\log n)$ by bounded variation of the smooth divided difference and $O(\log n)$ variation of the log sum.

Choose an interval $U\Subset X^\circ$ slightly wider than $I_{q_0}$ and put
\[
 I_m({\bar q})=\frac1{m!}\int_{U^m}
 \frac{\Vd(x)^2 e^{(m/{\bar q})\sum_i V(x_i)}}{\prod_{i,h}(x_i+x_h)}\prod_i\dd x_i .
\]
We claim
\begin{equation}\label{quad}
 \log e_m(K_n^{-1})=-m\log(4\pi^2)+\log I_m({\bar q})+c({\bar q}_0)+o(1)
\end{equation}
with the same $c({\bar q}_0)=\eta_{{\bar q}_0}(\mathfrak r\circ z^{-1})$ for $m+1$. Here are details of the uniformity in the midpoint argument of \cite[Section 4]{middle}.

The hole measure uniquely maximizes $\eta(V)-I(\eta)$ at its mass, even without the upper cap on $U$, by the level condition. In the parameter coordinate its density has supremum strictly below one. For the discrete sum and for products with any subset of coordinates integrated over $U$, configurations outside a fixed weak neighborhood of $\eta_{{\bar q}_0}$ have probability at most $e^{-cn^2}$, with empirical measure scaled by $1/n$. To see this, use the truncated kernel upper bound as in Section~\ref{separ}. At contact the corner in the fully discrete sum can be assigned zero for lower semicontinuity of $G$; any mass there is excluded by node counting. For the lower bound use quantiles of $({\bar q}/{\bar q}_0)\eta_{{\bar q}_0}$ separated in parameter by $(1+\eps)/n$. Round discrete coordinates and integrate the others over small intervals of radius $\eps/(8n)$ about their targets. The lost logarithmic volume and factorials are $O(n\log n)$, and short-distance pairs are controlled by the spacing as before. The same proof applies after removing one label.

Localize the discrete sum to $U$. Outside $U$ the insertion potential $V-2G\eta_{{\bar q}_0}$ has a strict gap from the band level. For typical remaining points truncation gives this upper bound with half the gap. For a lower bound average over unoccupied nodes of an interior subinterval of the band. There are at least $cn$ such nodes by strict slack. The excess singular part beyond a cutoff $\delta$ in distance has average $O(\delta(1+|\log\delta|))$ after division by $n$, by summing $\log(Cn/j)$ over neighboring ranks for each remaining node. Thus Jensen gives an exponentially better denominator. Atypical configurations cost $e^{-cn^2+O(n\log n)}$ by the removed-label estimate and the same denominator on typical configurations. Summing over labels costs only $m$. The bounded correction $\mathfrak r/n$ now gives $c({\bar q}_0)+o(1)$ by concentration.

For clarity, round the parameter endpoints of $U$ to cell boundaries for the contour argument. At fixed other real coordinates $y_i$ the remaining function is
\[
 H(t)=\frac{z'(t)}{2z(t)}e^{nV(z(t))}
 \prod_{i<m}\left(\frac{z(t)-y_i}{z(t)+y_i}\right)^2 .
\]
Integrate $-\pi\tan(\pi nt)H(t)/(2\pi i)$ round the rectangle of height $\pm h_0$. Residues give the midpoint sum with mesh $1/n$. On the horizontals replace the tangent factor by $\mp i\pi$ at cost $O(e^{-2\pi n h_0})$ times the maximum modulus of $H$. On the verticals the tangent is bounded and the strict gap persists by upper semicontinuity. On the horizontals the limiting log modulus divided by $n$ is at most the level plus
$2\pi h_0\|\eta_{{\bar q}_0}^{\,t}\|_\infty+O(h_0^2)$, where the superscript denotes parameter density. Indeed the smooth real terms change by $O(h_0^2)$ and
$\int_{\mathbb R}\log(1+h_0^2/u^2)\dd u=2\pi h_0$.
Fix $h_0$ first using strict slack, then the weak neighborhood by continuity there. Deforming the horizontal integrals back gives a relative error $O(e^{-cn})$ on good configurations: the real integral is bounded below by Jensen on an interior interval, using continuity of its averaged logarithm. Endpoint rounding costs the same by the gap. Bad configurations are negligible under both consecutive mixed laws by the preceding concentration estimate. If $Z$ and $Z'$ denote consecutive mixed integrals, restricting both to the same good set of the other coordinates changes each by a relative $O(e^{-cn^2})$. On that set the conditional estimate gives $Z'/Z=1+O(e^{-cn})$. Iterating at most $n$ times and restoring the original fixed walls of $U$ proves \eqref{quad}.
\end{proof}

\subsection{A uniform mean estimate}
\begin{resultbox}
The mean of the potential under the continuous law differs from its equilibrium value by $O(m^{-2})$ as in \eqref{mean}, uniformly for $\bar q$ near $\bar q_0$.
\end{resultbox}
\begin{proof}
We prove for the law of $I_m({\bar q})$ and empirical probability $P_m$ that
\begin{equation}\label{mean}
 |\EE P_m(V)-\nu_{\bar q}(V)|\le C m^{-2}\qquad (|{\bar q}-{\bar q}_0|<\delta).
\end{equation}
Shrink $U$ and $\delta$ if necessary. The band endpoints remain separated from one another and from the walls. The density of $\nu_{\bar q}$ is $\sqrt{(x-u)(v-x)}\,h_{\bar q}(x)$ on $[u,v]=I_{1-{\bar q}}$. The factors $h_{\bar q}$ extend analytically and stay bounded away from zero on a common complex neighborhood of $U$. Indeed finite Hilbert inversion in $x^2$ uses the divided difference of $-W_{\bar q}'(\sqrt t)/2$, $W_{\bar q}=V/{\bar q}$, against the arcsine law on $[u^2,v^2]$ for the transformed density $\nu_{\bar q}'(\sqrt t)$. Map this interval affinely to $[-1,1]$; the integral varies continuously in the analytic norm. Positivity at ${\bar q}_0$ gives the assertion. Both walls retain a strict potential gap.

Write $X_f=(P_m-\nu_{\bar q})(f)$. In log coordinates truncate $2G$ after $m$ terms of its exponential series. The diagonal is $O(\log m)$, the discarded kernel has $L^1$ norm $O(1/m)$ and the Fourier transform of the truncation is at least $8/(1+\xi^2)$. Expanding the truncated energy about $\nu_{\bar q}$, its mixed error is $O(1/m)$ by the uniform density bound. The first variation is nonpositive in the exponent. Jensen on $\nu_{\bar q}^{\otimes m}$ gives the matching denominator up to $\exp(O(m\log m))$, since the density relative to $dx/(2x)$ is bounded. Thus the probability that the truncated $2G$ energy of $P_m-\nu_{\bar q}$ exceeds $t^2$ is at most $\min(1,e^{-m^2t^2/2+Cm\log m})$. Fourier duality with a bounded $H^1$ extension yields
$\EE|X_f|^s\le C_s\|f\|_{C^1}^s(\log m/m)^{s/2}$.
Boundary terms in integration by parts are exponentially small. Indeed, condition on all other points, truncate the logarithm at the wall and use Jensen against $\nu_{\bar q}$ in the denominator. The gap gives $e^{-cm}$ in a fixed weak neighborhood, while the crude bound $e^{Cm}$ outside is absorbed by $e^{-cm^2}$ from the energy tail and a finite net of smooth tests.

For an analytic velocity $h$ set
\[
 Q_h(x,y)=\frac{h(x)-h(y)}{x-y}-\frac{h(x)+h(y)}{x+y},\qquad
 \mathcal U h=h W_{\bar q}'+2 Q_h\nu_{\bar q}.
\]
The equation $\mathcal U h=f-\omega(f)$, with $\omega$ the conductor probability on $[u,v]$, has a bounded right inverse between nested analytic neighborhoods with fixed loss of radius. To see this, on the band it reduces to $-4x\,{\rm pv}\int h(y)\dd\nu_{\bar q}(y)/(x^2-y^2)$. Put $G_f(t)=-(f(\sqrt t)-\omega(f))/(4\sqrt t)$, of zero arcsine mean. Finite Hilbert inversion gives
\[
 h(y)=\frac{2y\sqrt{(y+u)(v+y)}}{\pi^2 h_{\bar q}(y)}
 \int_{u^2}^{v^2}\frac{G_f(t)-G_f(y^2)}{t-y^2}
 \frac{\dd t}{\sqrt{(t-u^2)(v^2-t)}} .
\]
This follows by taking the jump of the arcsine transform multiplied by the square root of the endpoint polynomial. Continue the full equation analytically, and use Cauchy estimates on the divided difference.

Let $a_s(R)$ be the supremum of absolute mixed expectations of $s$ centered tests of analytic sup norm one on the $R$-neighborhood of $U$, $a_0=1$. Integrate by parts against $\prod_{i=2}^s X_{f_i}$ using the above $h$ for $f_1$. After division by $m^2$ the drift is $P_m(hW_{\bar q}')+Q_h[P_m,P_m]$; its constant at $\nu_{\bar q}$ vanishes by equilibrium. The diagonal $h'-h/x$ comes exactly from the Jacobian and $dx/(2x)$. There is no $m^{-1}$ drift. A hit on a test contributes $m^{-2}P_m(hf_i')$. Express $Q_h[P_m-\nu_{\bar q},P_m-\nu_{\bar q}]$ by two Cauchy integrals on intermediate contours. The resolvents are bounded on the smaller neighborhood. Hence for $R'<R$,
\[
 a_s(R)\le C_s\{a_{s+1}(R')+m^{-2}(a_{s-2}(R')+a_{s-1}(R'))+e^{-cm}\}
\]
for $s\ge2$, and $a_1(R)\le C(a_2(R')+e^{-cm})$. Choose five fixed increasing radii. At the smallest $a_5=O((\log m/m)^{5/2})=O(m^{-2})$. Apply the bounds in order $4,3,2,1$ on increasing radii using $a_i\le2^i$ in the $m^{-2}$ terms. This proves \eqref{mean}.
\end{proof}

\subsection{Moving the constant}
\begin{resultbox}
The remainder $C_m$ after subtraction of the equilibrium energy satisfies $|C_m'(\bar q)|\le C$ near $\bar q_0$. Consequently \eqref{ratio} and \eqref{match} hold for every sequence $k/n\to q_0\in(0,1)$.
\end{resultbox}
\begin{proof}
Put $\mathcal F({\bar q})=F(1)-F(1-{\bar q})$, $f_0({\bar q})=\mathcal F({\bar q})/{\bar q}^2$ and $C_m({\bar q})=\log I_m({\bar q})-m^2f_0({\bar q})$. Maximization of $\nu(V)/{\bar q}-I(\nu)$ on probabilities on $U$ gives $f_0'({\bar q})=-\nu_{\bar q}(V)/{\bar q}^2$ by the envelope inequalities. Differentiating the integral therefore gives $|C_m'({\bar q})|\le C$ by \eqref{mean}. We use \cite[Theorem 10.1]{middle} only at ${\bar q}_0$. Its fixed analytic field $V/{\bar q}_0$ has a positive analytic square root density factor, interior support and strict exterior gap on $U$, as verified above. In the present normalization it gives
\[
 C_m({\bar q}_0)=m\log(2\pi)-\tfrac1{12}\log m+C_*+O(m^{-1}).
\]
Thus $C_{m+1}({\bar q}+1/n)-C_m({\bar q})=\log(2\pi)+O(|{\bar q}-{\bar q}_0|+1/n+1/m)$. By continuity of \eqref{slope} the centered difference $n^2[\mathcal F({\bar q}+1/n)-\mathcal F({\bar q})]$ equals $E+o(1)$. Equation \eqref{quad} now gives \eqref{ratio}, including the factor $4\pi^2/(2\pi)$. Section~\ref{extract} proves \eqref{match} along every such sequence and hence uniformly on compact interior fractions.
\end{proof}

\section{The last levels}\label{bottom}
The complement now has $m=o(n)$ points. We keep the exact dependence of its equilibrium energy on $m/n$. Truncating that energy before taking adjacent differences would lose the overlap with the interior.

\subsection{Localization and the small cloud}
\begin{resultbox}
For $1\le m=o(n)$, localization and quadrature give $\log Z_m^-=\log I_m(\bar q)-m\log(4\pi^2)+O(\bar q)$. The energy difference has expansion \eqref{smallhole} with $P_0$ analytic at zero and $P_0(0)=0$.
\end{resultbox}
\begin{proof}
Take $U$ a fixed small interval about $x_*$, endpoints rounded as above. In \eqref{inverse} one may discard points outside $U$ at relative cost $O(e^{-cn})$. Conditional on the other $m-1$ points, the exterior weight is at most $e^{n(V_*-c_1)+O(\log n)}$. In a smaller interval with $V>V_*-c_1/4$ there are order $n$ unused nodes. For each fixed other point the sum of $G$ over these nodes is $O(n)$ by the bound $\log(Cn/|i-h|)$. Jensen gives a lower bound $e^{n(V_*-c_1/4)-O(m+\log n)}$ inside. Sum over labels. The contour proof of \eqref{quad} now works for every choice of the other points in $U$: the horizontal exponent is at most $n(V_*+Ch_0^2)+O(m+1)$ and the vertical exponent at most $n(V_*-c_2)+O(m+1)$. Take $Ch_0^2<\pi h_0$ and use Jensen on a smaller fixed interval for the real integral. The relative error is exponentially small. Thus
\[
 Z_m^-:=e_m(K_n^{-1})=(4\pi^2)^{-m}I_m({\bar q})e^{O(m/n)}.
\]

Put $a_*=-V''(x_*)$, $\kappa=4x_*^2a_*$, $r=\sqrt {\bar q}$, $x=x_*+ry/\sqrt{a_*}$ and
\[
 W_r(y)=(V_*-V(x))/r^2,\qquad H_r(y,t)=-\log(1+r(y+t)/\sqrt\kappa).
\]
On any prescribed fixed disk these are analytic for small $r$, with $W_0=y^2/2$, $H_0=0$. Let $\sigma$ be the semicircle $\sqrt{4-u^2}\dd u/(2\pi)$ on $[-2,2]$. Define
\[
 \mathcal L_r(\nu)=-\nu(W_r)+\iint(\log|y-t|+H_r(y,t))\dd\nu(y)\dd\nu(t).
\]
We construct its local equilibrium as the image of $h\sigma$ under $u\mapsto b+cu$ (here $b$ is a local translation). Put
\[
 p(u)=c\left(W_r'(b+cu)-2\int\partial_1H_r(b+cu,b+ct)h(t)\dd\sigma(t)\right),
 \quad \dd\omega=\frac{\dd u}{\pi\sqrt{4-u^2}} .
\]
Solve
\begin{equation}\label{ift}
 \int p\dd\omega=0,\quad \int up\dd\omega=2,\quad
 h(u)=\int\frac{p(u)-p(v)}{u-v}\dd\omega(v).
\end{equation}
On the disk algebra the map is analytic because $p$ extends to a larger disk and uses $h$ only on the segment. At $r=0$, $p=cb+c^2u$. The first two derivatives in $(b,c)$ form $\operatorname{diag}(1,4)$ at $(0,1)$, their derivatives in $h$ vanish and the last diagonal block is identity. The implicit function theorem yields $h=1+O(r)$.

Indeed $\frac12\sqrt{z^2-4}\int p(v)\dd\omega(v)/(z-v)$ behaves as $1/z$ and equals $(p(z)-h(z)\sqrt{z^2-4})/2$ near the cut. Its jump gives the transform of $h\sigma$ and the boundary sum gives $p$. Thus the first variation is constant on the support and its exterior derivative in $u$ is $-h(u)\sqrt{u^2-4}$ with branch asymptotic to $u$. Beyond a large fixed disk in the scaled real interval, $W_r\ge c_2 y^2$ dominates the bounded smooth term and logarithmic growth. Outside $U$ use $V<V_*-c_3$ and $G\ge0$. The physical measure obtained by multiplying by ${\bar q}$ has density $O(r)$, below $g$. It is the global hole optimizer by positivity of $I$.

Let $\nu_r$ denote the scaled equilibrium. To transport $\sigma$ to it use the flow with $h_s=1+s(h-1)$ and velocity
\[
 v_s(u)=-\frac{\int_{-2}^u(h(t)-1)\sqrt{4-t^2}\dd t}{h_s(u)\sqrt{4-u^2}} .
\]
The numerator vanishes at both ends, with a factor of order $3/2$. The quotient extends analytically through each end and is single valued by cancellation of both sign changes. It is $O(r)$ on smaller fixed disks. The continuity equation gives transport to $h\sigma$ at time one. Compose with the affine change to obtain $T_r$. Disk sizes are fixed before shrinking $r$.

The function $P_0({\bar q})=\mathcal L_r(\nu_r)-\mathcal L_0(\sigma)$ is analytic in ${\bar q}$: the divided difference of $T_r$ is near one and reflection replaces $r$ by $-r$. The second moment of $\sigma$ is one and $\int\log|u|\dd\sigma=-1/2$ by the beta integral, so $\mathcal L_0(\sigma)=-3/4$. Expanding the energy of the complement gives exactly
\begin{equation}\label{smallhole}
 \mathcal F({\bar q})={\bar q}V_*+{\bar q}^2\{\tfrac12\log({\bar q}/\kappa)-\tfrac34+P_0({\bar q})\}.
\end{equation}
\end{proof}

\subsection{An integral estimate uniform down to one point}
\begin{resultbox}
With $r=\sqrt{\bar q}$ the rescaled integral satisfies \eqref{transport} uniformly for $1\le m=o(n)$, including bounded $m$.
\end{resultbox}
\begin{proof}
After scaling, $I_m=e^{mnV_*}(r/\sqrt\kappa)^{m^2}J_m(r)$ where $J_m$ has factor $1/m!$, squared Vandermonde and exponent $-m\sum W_r+\sum_{i,p}H_r(y_i,y_p)$. For $J_m(0)$ integrate over the whole real line. We prove
\begin{equation}\label{transport}
 \log(J_m(r)/J_m(0))=m^2 P_0({\bar q})+O({\bar q}).
\end{equation}
For either normalized integral the probability of any $|y_i|>B$ is at most $Ce^{-cmB^2}$ for large $B$. Divide a conditional density by $\prod_{h\ne i}(1+|y_h|)^2$. Its numerator is bounded by $e^{-cmy^2+Cm}(1+|y|)^{2(m-1)}$, and the integral below by $e^{-Cm}$ by Jensen on $[-1,1]$, since the average of $\log(|y-t|/(1+|t|))$ is bounded below uniformly in $t$. Sum over labels.

Under $y=T_r(u)$ put
\[
 A_r(u)=-W_r(T_r(u))+u^2/2,\qquad
 B_r(u,v)=\log\frac{T_r(u)-T_r(v)}{u-v}+H_r(T_r(u),T_r(v)).
\]
The diagonal supplies precisely the Jacobian. Equilibrium gives $A_r+2B_r\sigma$ constant on the cut and hence on the disk. For $\Xi=\sum\delta_{u_i}-m\sigma$ the exact log change is
\[
 m\sum A_r+\sum_{i,p}B_r(u_i,u_p)=m^2P_0({\bar q})+B_r[\Xi,\Xi].
\]
The first two coefficients of $T_r-u$ in $r$ are polynomials of degrees at most two and three. Indeed in \eqref{ift} the corresponding coefficients of $p$ have degrees at most two and three, hence those of $h$ at most one and two. For a polynomial of degree $p$ with zero semicircle mean, its weighted primitive divided by $\sqrt{4-u^2}$ is $(4-u^2)$ times a polynomial of degree at most $p-1$, by differentiating $(4-u^2)^{3/2}$ times that polynomial and counting dimensions. Expand the velocity and flow to second order. Consequently the double difference $B_r(u,v)-B_r(u,0)-B_r(0,v)+B_r(0,0)$ is $O({\bar q})$ on fixed disks and its order-${\bar q}$ term is $c_{11}uv$.

For $m\ge\log n$ choose $B$ fixed so cutting to $[-B,B]$ and its transported image (containing $[-B/2,B/2]$) costs $O(n^{-3})$ in relative terms. Choose $R>4(B+2)$ and then the analytic disk larger than $R$. Let $X_0$ be a Gaussian Hermitian matrix with density proportional to $e^{-m\Tr X_0^2/2}$ in the trace metric. Its eigenvalues have the normalized $J_m(0)$ law by Weyl integration. On $\|X_0\|_{\rm op}\le B$ put
\[
 Y=\sup_{|w|=R}|\Tr(w-X_0)^{-1}-m C\sigma(w)|.
\]
We show $\EE[{\bf1}_{\|X_0\|_{\rm op}\le B}e^{b_1Y^2}]\le C$ for some fixed $b_1>0$.

Use a Lipschitz cutoff $\chi$ equal to one up to $B$, zero from $B+1$. On either circle of radius $R,R/2$ write $\mathcal R_0=\Tr(w-X_0)^{-1}$ on its support. Gaussian integration by parts in an orthonormal Hermitian basis gives
\[
 w\EE(\chi \mathcal R_0)=m\EE\chi+m^{-1}\EE(\chi (\mathcal R_0)^2)+O(e^{-cm}).
\]
Indeed $\sum E_i A E_i=\Tr(A)I$ and the cutoff derivative costs $O(m^{-1/2}\Pr(\|X_0\|_{\rm op}>B))$. By Gaussian Poincar\'e the variance of $\chi \mathcal R_0$ is bounded: the trace gradient is $O(\sqrt m)$ and the $O(m)$ cutoff term lives on an exponentially rare event. Replacing $\chi$ by $\chi^2$ in the quadratic term costs exponentially little. Hence $h=\EE(\chi \mathcal R_0)/m$ satisfies $h^2-wh+1=O(m^{-2})$. Smallness selects the semicircle branch, giving mean error $O(1/m)$ for the trace.

Project onto the operator norm ball of radius $B$ in Hilbert--Schmidt metric. The projection is nonexpansive and changes the cutoff mean by $O(me^{-cm})$. The projected trace is $O(\sqrt m)$-Lipschitz. Gaussian concentration gives a bounded exponential square moment of its centered real and imaginary parts at each point for a small coefficient. The exterior Cauchy formula bounds the supremum at $R$ by the root mean square at $R/2$. Jensen proves the assertion. Double Cauchy integration now bounds $|B_r[\Xi,\Xi]|\le C dY^2$. For $Cd<b_1/2$ the inequality $|e^t-1|\le |t|e^{|t|}$ proves \eqref{transport}.

If $1\le m<\log n$, use $B=\log n$ and the quadratic Taylor polynomial in $r$ of the transport. It is increasing on this interval and its image contains $[-B/2,B/2]$. The first two identities for the coefficients extend to the whole line by polynomial identity. The log change there on the box is
\[
 m^2 P_0({\bar q})+{\bar q} c_{11}(\Tr X_0)^2+O(m^2 r^3(1+B)^{12}).
\]
Indeed Taylor expansion of $V$ through degree four after division by $r^2$ has remainder $O(r^3|T|^5)$, and the two logarithms have polynomial remainders of at most the stated order since $r(1+B)^2=o(1)$. The remainder divided by ${\bar q}$ is $O(m^{5/2}(1+B)^{12}/\sqrt n)=o(1)$. The trace is normal of variance one. Its quadratic exponential has mean $(1-2dc_{11})^{-1/2}=1+O({\bar q})$, and the discarded tail costs $O(e^{-c\log^2 n})$ by Cauchy--Schwarz. This proves \eqref{transport} also across the cutoff in $m$.
\end{proof}

\subsection{Which zero is the last level?}
\begin{resultbox}
For $1\le m=o(n)$ set $b_m=Z_m^-/Z_{m-1}^-$. Then $b_m\lambda_{n-m+1}=1+O(m/n)$, and the lower formula \eqref{low} holds with $j=m-1$.
\end{resultbox}
\begin{proof}
Monic Hermite norms give $J_m(0)=(2\pi)^{m/2}m^{-m^2/2}\prod_{p=0}^{m-1}p!$. Write $A({\bar q})={\bar q}^2P_0({\bar q})$. We have obtained
\[
 Z_m^-=(2\pi)^{-3m/2}(n\kappa)^{-m^2/2}
 e^{mnV_*+n^2 A({\bar q})+O(m/n)}\prod_{p=0}^{m-1}p! .
\]
At zero the value is one. For $b_m=Z_m^-/Z_{m-1}^-$, $A''({\bar q})=O({\bar q})$ gives
\[ b_{m+1}/b_m=(m/(n\kappa))\exp(O((m+1)/n)).\]
Divide $\det(I-wK_n^{-1}/b_m)$ by its term of degree $m-1$. On $1/2\le|w|\le2$ the result is $1-w+O(m/n)$. Indeed by Newton monotonicity the two tails are bounded by $2u/(1-2u)+4v/(1-2v)$, $u=b_m/b_{m-1}$ (zero if $m=1$), $v=b_{m+1}/b_m$. Winding numbers are 0 and 1 on the boundary circles, hence the unique intervening zero is $b_m\lambda_{n-m+1}=1+O(m/n)$.

Set $m=j+1$. The centered difference of $n^2A$ equals $nA'((j+1/2)/n)+O(1/n)$ by analyticity. Therefore
\[
 \lambda_{n-j}=(2\pi)^{3/2}\frac{(n\kappa)^{j+1/2}}{j!}
 \exp\{-nV_*-nA'((j+1/2)/n)+O((j+1)/n)\}.
\]
Differentiating \eqref{smallhole} proves \eqref{low}. In particular the error after omitting $R_j$ is $O(1/j+(j+1)/n)$ in logarithms for $1\ll j\ll n$, since $\log R_j=1/(24(j+1/2))+O(j^{-3})$.
\end{proof}

\section{Putting the estimates together}
The only remaining issue with \eqref{phase} is the choice of a branch when the action is close to its maximum. We verify monotonicity up to the stated cutoff, which still contains all $n$ roots.

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
By Stirling with differentiated remainder, $\Delta(a)=O(1/a)$ and $\Delta'(a)=O(1/a^2)$ for $a\ge1$. On $0<a\le1$ use \eqref{H}, including its derivative. On $1\le a\le\sqrt n$ use \eqref{small} and boundedness of $\Delta'$. Thus $H_n'\ge c\log n$ throughout $0<a\le\sqrt n$. For larger $a$ to the cutoff the derivative of the first term in \eqref{phase} is $\pi^2/S_z'(Q_z(\pi a/n))\ge c/\log n$. Indeed \eqref{smallhole} gives
$S_z'(1-{\bar q})=\log(\kappa/{\bar q})+O({\bar q})$, ${\bar q}\ge1/(4n)$ here, and \eqref{slope} applies inside. The phase derivative is $O(1/n)$. The limiting left value and right value of $H_n$ are $-\pi/2$ and $\pi(n-1/4)+O(1/n)$, respectively. This proves existence and uniqueness.

Write $a_0=E/\pi$. If $a_0\le\sqrt n/2$, the bounded discrepancy $\Delta(a_0)$ and the derivative bound keep the root below $\sqrt n$ and give $|a-a_0|=O(1/\log n)$. Otherwise $|a-a_0|=O(\log n/\sqrt n)$ by the global bound. For $k/n\to1$ this improves to $O(\log n/n)$. Thus the phase formula at the bottom has log error $O((j+1+\log n)/n)$.

Suppose uniformity fails and pass to a violating subsequence with $k/n$ convergent. An interior limit gives \eqref{match} by Section~\ref{mid}, and limit one gives \eqref{low}. For limit zero under separation take a fixed index or $k\to\infty$ and use quadrature or Section~\ref{separ}. At contact take a bounded $k/\log n$ or one tending to infinity and use the two parts of Section~4. In the latter case $E\to\infty$ by \eqref{small}. Wherever $E\to\infty$, the touching factor is $2\pi e^{-E}(1+o(1))$. Wherever $k\to\infty$ in the separated case, Proposition~\ref{cont} gives $\mu_k e^{\tau\ell}\to2\pi$. Outside the lower end $R_j\to1$. All possibilities contradict the choice of subsequence.
\end{proof}

\paragraph{The cost of dropping the phase.}
The Lipschitz bound for $\log\cosh$ shows that replacing $\pi a$ by $E$ changes the log model by $O_z(1/\log n)$ globally. For fixed $k$, \eqref{small} and \eqref{H} give $a_0=\pi\ell/\log n+O_k(\log\log n/\log^2 n)$ and $a=\pi k/\log n+O_k(1/\log^2 n)$. Thus
\[
 \log\frac{\lambda_k}{\pi\sech(E)R_j}
 =-\frac{\pi^4(k-1/4)}{2\log^2 n}
 +O_{k,z}\left(\frac{\log\log n}{\log^3 n}\right).
\]
This is a fixed-index asymptotic as $\log n\to\infty$. Its leading term alone gives $-1.216$ for $k=1$ and $n=240$, whereas the quadratic grid in Section~9 gives $-0.190$. At this size the leading term is a poor numerical estimate. If $k/\log n\to b'>0$ is finite, the mean value theorem in \eqref{H} and in $\log\cosh$ gives instead $(\pi\tanh(\pi^2 b')\Delta(\pi b')+o(1))/\log n$. This explains why the phase matters in the whole upper window. We assert no global rate for the error in Theorem~\ref{main}.

\subsection{Two limits on uniformity}
The grid $z(t)=t^4$ lies outside the theorem. To see that one cannot simply drop the endpoint speed assumption, let $h(x)=\log((1+x)/(1-x))$. Substitution $t=x^{1/4}u$ gives $4xV'=V-2h$, whence $16x^2V''=-3V+6h-8xh'<0$ since $xh'>h>0$. Yet $(K_n)_{00}=4$, inconsistent with any real phase in \eqref{touch}, whose first level is at most $\pi+o(1)$.

Even linear grids disallow a supremum over the entire class. Take $z_n(t)=t+\eps_n$, $\eps_n=e^{-n^2}$, $k=\lfloor\log n\rfloor$. A row sum bounds the norm difference from the Hilbert matrix by $O(n^2\eps_n)$, so the limit is $\pi\sech(\pi^2)$ by \cite{upper}. On the parameter interval the energy change for each competitor is bounded by $4\eps_n\int_0^1\int_0^1(t+s)^{-1}\dd t\dd s$. Secants of length $\sqrt{\eps_n}$ and convexity then bound the action difference by $O(\sqrt{\eps_n})$ since the unshifted slope is bounded near zero. Thus $E\to\pi^2$ by \eqref{small}, whereas $\tau\ell\to0$ by the elliptic formula. In log coordinates the continuous operator is convolution by $J_0$ restricted to an interval of length asymptotic to $n^2$. Its norm is at most $\pi$. Compress to $k$ normalized indicators of intervals of length $n$ separated by gaps of length $n$. The diagonals are $\int J_0(v)(1-|v|/n)_+\dd v\to\pi$, and off-diagonal row sums are at most $kn e^{-n/2}$. Thus $\mu_k\to\pi$ and the ratio to \eqref{sep} tends to $2/(1+e^{-2\pi^2})$.

\section{Numerical checks}
We use the two grids in Figure~\ref{fig:both}. For the affine grid $V''<0$ follows by integrating $-\log|t-s|$ and differentiating the smooth term twice. For $z=t+ct^2$, $c=4/5$, put $p=1+2ct$, $U=V(z(t))/2$. Splitting the divided difference gives $U'\ge\log((1-t)/t)-c$ and $U''\le-1/(t(1-t))+c^2/p^2+c^2$ since $2c/u-p^2/u^2\le c^2/p^2$. Hence
\[
 p^3 V''(z(t))/2=pU''-2cU'
 \le-\frac1{t(1-t)}-\frac{2c}{1-t}
 +2c\log\frac t{1-t}+c^2(p+p^{-1}+2)<0
\]
by $\log(t/(1-t))<1/(1-t)$ and $1\le p\le13/5$.

The program \texttt{anc/whole.py} diagonalizes the original matrices at 170 decimal digits for $n=60$. It solves \eqref{balance}, differentiates \eqref{moment} by complex steps and integrates \eqref{der}. For separation it computes $\log\mu_k$ by Gauss--Legendre quadrature in log coordinates. The maximum absolute log errors were $0.006089$ and $0.002440$ rounded up for contact and separation respectively. Increasing the integration mesh from 600 to 1600 changed the predicted log levels by less than $1.8\cdot10^{-6}$ and $5.0\cdot10^{-6}$ respectively. The 84- and 108-point continuous calculations agreed after conversion of the first 60 logarithms to double precision.

\begin{figure}[ht]
\centering\includegraphics[width=\linewidth]{correction.pdf}
\caption{Left, absolute log errors at four upper indices on the quadratic grid. Lines join the sampled indices. Right, $\ell(\log\mu_k+\tau\ell-\log(2\pi))$ for $X=[0.2,1.2]$. The dashed line is the prediction of Proposition~\ref{cont}.}\label{fig:cor}
\end{figure}
For the upper levels alone, \texttt{anc/phase.py} uses a double precision symmetric eigensolver and direct quadrature in the endpoint variable. The signed values of $\log(\lambda_k/\Lambda_{n,k})$ at $n=240$ are
\begin{center}
\begin{tabular}{@{}rrr@{}}
\toprule $k$ & Without phase & With phase\\\midrule
1 & $-0.189767$ & $-0.00010165$\\
2 & $-0.197207$ & $-0.00000182$\\
5 & $-0.073594$ & $+0.00008034$\\
10 & $-0.035134$ & $+0.00012057$\\\bottomrule
\end{tabular}
\end{center}
In the continuous computation the scaled residual at $k=60$ is $-0.2499972$. These checks do not certify error bounds.

\appendix
\section{The first correction for the continuous operator}\label{app}
We prove Proposition~\ref{cont}. The oscillatory interval determines the index and the gap determines the amplitude. Two finite parts enter separately, but their combination is fixed by Legendre's relation.

\subsection{Index and continuation}
Write $x_-=z(0)>0$, $x_+=z(1)$,
\[
 P(x)=(x^2-x_-^2)(x_+^2-x^2),\quad
 {T_+}=\int_{x_-}^{x_+}\frac{\dd x}{\sqrt P},\qquad
 {T_0}=\int_0^{x_-}\frac{\dd x}{\sqrt{-P}} .
\]
Then $2\pi {T_0}/{T_+}=\tau$. Reflecting the negative interval in the truncated Hilbert transform with a gap gives the symmetric setting of Katsevich's commuting differential operator \cite{Kat10}. In our sign convention the differential expression $\mathcal D f=-(Pf')'+2x^2 f$ satisfies $\mathcal D_x(x+y)^{-1}=\mathcal D_y(x+y)^{-1}$ by differentiation. The regular solutions have zero endpoint flux, so integration by parts gives commutation. We take the Friedrichs realization: the log solution at either end has infinite form energy. Regular endpoint values are admitted by the form closure. In the distance $s$ to an endpoint, use a cutoff linear in $\log s$ between $\eps^2$ and $\eps$. Its weighted derivative costs $O(1/|\log\eps|)$ in the form. The spectrum is simple by the Wronskian. The comparison below with a bounded perturbation of the Legendre problem gives discreteness and the usual node count: along the bounded interpolation simple zeros cannot merge by uniqueness or pass through an endpoint, where a nonzero regular solution has nonzero leading coefficient by Frobenius expansion.

The operator $C$ is positive and injective by the Laplace representation. Every minor on two increasing tuples is positive by Cauchy's formula. On the ordered simplex each exterior power has a strictly positive kernel, hence a simple top level with a strictly positive eigenfunction by positivity improvement. Consequently the decreasing levels are simple and the determinant of the first $k$ eigenfunctions at distinct interior points never vanishes. The $k$-th has at most $k-1$ distinct zeros. Its smoothness follows from the integral equation, so it is also a differential eigenfunction by commutation and simplicity. Induction with the node count fixes its differential index to be $k$.

Write the differential level as $w^2$ for large $k$ and normalize $f(x_-)=1$. Continuation by $Cf/\mu_k$ solves the same equation on $x>-x_-$. At $-x_-$ it has leading term $-\log(x+x_-)/\mu_k+O(1)$ and derivative $-1/(\mu_k(x+x_-))+O(|\log(x+x_-)|)$ by subtracting the endpoint value in the integral. Evaluate the constant Wronskian $P(x)(f'(x)f(-x)+f(x)f'(-x))$ at $-x_-$ and at zero:
\begin{equation}\label{wr}
 P'(x_-)/\mu_k=2P(0)f(0)f'(0).
\end{equation}

\subsection{The oscillatory interval}
Set $dt=dx/\sqrt P$, $t(x_-)=0$, $Y=P^{1/4}f$. The equation becomes $-Y''+V_{\rm Liou}Y=w^2Y$, with
\[
 V_{\rm Liou}=2x^2+P''/4-P'^2/(16P).
\]
Primes on $P$ denote $x$ derivatives. At each endpoint $V_{\rm Liou}=-1/(4\,\mathrm{dist}^2)+O(1)$ with analytic even remainder since the distance in $x$ is analytic in the squared Liouville distance with a simple zero there. Subtract $V_0=-(\pi/{T_+})^2/(4\sin^2(\pi t/{T_+}))$. Its regular levels are $(\pi\ell/{T_+})^2$ with functions $\sqrt{\sin(\pi t/{T_+})}P_{k-1}^{\rm Leg}(\cos(\pi t/{T_+}))$ by the Legendre equation. The perturbation $W=V_{\rm Liou}-V_0$ is bounded and continuous. By min--max the shift is bounded. The normalized perturbed eigenfunction has orthogonal component $O(1/k)$ off the corresponding unperturbed line by the gap and the projected equation. Projection onto that line gives a shift equal to the unperturbed mean of $W$ plus $O(1/k)$. This mean tends to ${T_+}^{-1}\int W$: for polynomials in the cosine the Legendre recurrence coefficients tend to $1/2$ off the diagonal and zero on it, so return paths give the arcsine moments. Approximate uniformly to conclude. Taking the square root,
\[
 w=\pi\ell/{T_+}+A/(2\pi\ell)+o(\ell^{-1}),\qquad A=\fp\int_0^{T_+} V_{\rm Liou}\dd t .
\]
The finite part adds $1/(4\eps)$ per deleted endpoint of length $\eps$ in Liouville coordinates. The finite part for $V_0$ vanishes by its cotangent primitive.

\subsection{The growing solution}
In the gap take $R=-P$, $t=\int_x^{x_-}\dd x/\sqrt R$, $Y=R^{1/4}f$. Now $Y''=(w^2-V_{\rm Liou})Y$ with the same rational expression, $V_{\rm Liou}=1/(4t^2)+O(1)$ and $Y/\sqrt t\to c=\sqrt{P'(x_-)/2}$. Put $W=-V_{\rm Liou}+1/(4t^2)$, $u=\sqrt t I_0(wt)$, $v=\sqrt t K_0(wt)$ with modified Bessel functions. Their Wronskian is $-1$. Hence $g_1=Y/(cu)$ satisfies
\[
 g_1(t)=1+\int_0^t[u(s)v(s)-v(t)u(s)^2/u(t)]W(s)g_1(s)\dd s .
\]
The bracket lies between zero and $u(s)v(s)\le C/w$ by monotonicity of $v/u$ and the small and large argument Bessel estimates \cite{dlmf}. Thus $g_1=1+O(1/w)$ uniformly. At ${T_0}$ the bracket times $w$ tends to $1/2$ for $0<s<{T_0}$. Dominated convergence gives $g_1({T_0})=1+(2w)^{-1}\int_0^{T_0} W+o(1/w)$. Also $g_1'({T_0})=O(1/w)$ by differentiation since $\int_0^{T_0} u(s)^2\dd s/u({T_0})^2=O(1/w)$, splitting at ${T_0}/2$.

Use $u({T_0})=e^{wT_0}(2\pi w)^{-1/2}(1+1/(8wT_0)+O(w^{-2}))$ and $u'({T_0})/u({T_0})=w+O(1/w)$. Then
\[
 Y({T_0})=\frac{ce^{wT_0}}{\sqrt{2\pi w}}(1-B_0/(2w)+o(w^{-1})),\quad
 B_0=\fp\int_0^{T_0} V_{\rm Liou}\dd t=-1/(4{T_0})-\int_0^{T_0} W\dd t .
\]
Here the finite part subtracts $1/(4\eps)$. Since $R'(0)=0$, $P(0)f(0)f'(0)=Y({T_0})Y'({T_0})$, and \eqref{wr} yields
$\log\mu_k=\log(2\pi)-2T_0w+B_0/w+o(1/w)$.

\subsection{Cancellation}
In both finite parts $P'/\sqrt{|P|}$ has no constant boundary term, by even endpoint expansions and $P'(0)=0$. Integrating its derivative replaces $P'^2/P$ by $2P''$ under $\dd x/\sqrt{|P|}$. The remaining numerator is $(x_-^2+x_+^2)/4+x^2/2$. Write $K,E_2$ for complete elliptic integrals of the first and second kind at parameter $m_0$, with stars at $1-m_0$. Substituting $x=x_-\sin u$ and $x^2=x_+^2-(x_+^2-x_-^2)\sin^2u$ respectively gives
\[
 {T_0}=K/x_+,\quad {T_+}=K^*/x_+,\]\[
 B_0=\tfrac14(x_-^2+x_+^2){T_0}+x_+(K-E_2)/2,\qquad
 A=\tfrac14(x_-^2+x_+^2){T_+}+x_+E_2^*/2 .
\]
Legendre's relation now makes the coefficient of $1/\ell$ equal to
\[
 (T_+ B_0-T_0 A)/\pi=(K^*K-K^*E_2-KE_2^*)/(2\pi)=-1/4 .
\]
This proves Proposition~\ref{cont}.\hfill$\square$

\section*{Use of AI and verification status}
ChatGPT assisted with the arguments, computations, drafting and self-checks. Claude independently checked Appendix A of draft 7 in full, including numerical evaluation of the finite parts, and read Sections 5.3, 6.2--6.3 and 7.2--7.3 line by line without finding errors. The check did not cover every constant in the tensor estimates. The expanded argument in Section 5.3 was added in draft 8. This is not a formal verification, and the paper has not been peer reviewed.

\end{document}